\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Signed difference sets SDS(q\textasciicircum3, q\textasciicircum2+q+2, q+2) from affine lines, and their duals},
  pdfauthor={A. J. Johnson}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\SDS}{\mathrm{SDS}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\inv}{^{(-1)}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}

\begin{document}
\title[Signed difference sets from affine lines]{Signed difference sets \(\SDS(q^3,q^2+q+2,q+2)\) from affine lines, and their duals}
\author{A. J. Johnson}
\subjclass[2020]{05B10, 05B25, 51E20}
\keywords{Signed difference sets, finite geometry, affine lines, spreads, character sums}
\date{Version 1.4, 27 December 2026. Preprint, not peer reviewed. Machine-written; see Section~\ref{sec:ai}.}

\begin{abstract}
A signed difference set \(\SDS(v,k,\lambda)\) in an abelian group \(G\) of order \(v\) is a pair of disjoint
subsets \(P,N\) with \(|P|+|N|=k\) such that \(D=[P]-[N]\) satisfies \(DD^{(-1)}=(k-\lambda)[0]+\lambda[G]\) in
\(\Z[G]\). For every prime power \(q\) we give one with parameters \((q^3,q^2+q+2,q+2)\) in \(\F_q^3\) and
\(N=\{0\}\), as a sum of \(q+2\) affine lines minus an axis. The set \(P\) has one point on each line through
the origin, and each plane off the origin meets it in \(q\) or \(2q\) points; these two properties imply the
difference identity. The planes with \(2q\) points form a dual set \(P^*\) of the same kind, with \(P^{**}=P\),
and the dual of a set from the construction is again one. A variant, built on a relative difference set of
Davis, has the same parameters in \((C_p)^{2m}\times H\) for every abelian group \(H\) of order \(q=p^m\).
The construction for odd primes, and the theorem and the dual for every prime power, appeared in earlier
preprints of the author; at \(q=3\) the set is equivalent to an example of Gordon. AI systems produced the
proofs, programs and text. Human understanding: none; no person has checked the mathematics.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{signed difference set} \(\SDS(v,k,\lambda)\) in a finite abelian group \(G\) of order \(v\) is an
element \(D=[P]-[N]\) of the integral group ring \(\Z[G]\), with \(P,N\) disjoint and \(|P|+|N|=k\), such
that
\begin{equation}\label{eq:sds}
  DD\inv=(k-\lambda)[0]+\lambda[G].
\end{equation}
Here \(G\) is written additively, \([A]=\sum_{x\in A}[x]\) for a subset \(A\), and \(D\inv\) is the image of
\(D\) under \(x\mapsto-x\). We follow Gordon \cite{Gordon2023}. Difference sets are the case
\(N=\emptyset\), and group-developed weighing matrices are the case \(\lambda=0\). Our main result is the
following.

\begin{theorem}\label{thm:intro}
Let \(q\) be a prime power, let \(t\colon\F_q\to\F_q\setminus\{0\}\) be surjective, and let \(z_*\) be the
value that \(t\) takes twice. Put
\begin{align*}
 P={}&\{(0,0,z_*)\}\cup\{(1,0,s):s\in\F_q\}\cup\{(s,1,0):s\in\F_q\}\\
 &\cup\{(sd,s,t(d)):s,d\in\F_q,\ s\ne0\}.
\end{align*}
Then \([P]-[0]\) is an \(\SDS(q^3,q^2+q+2,q+2)\) in \((\F_q^3,+)\).
\end{theorem}

This is the coordinate form of Theorem~\ref{thm:main}. Section~\ref{sec:recipe} gives the construction
without coordinates and Section~\ref{sec:main} proves it. In version 2.0 of Gordon's table
\cite{GordonTableTwo} the cases \(q=5\) and \(q=7\), in \(C_5^3\) and \(C_7^3\), were still marked Open
(Appendix~\ref{sec:table}).

Every affine plane that misses the origin meets \(P\) in \(q\) or \(2q\) points, with exactly one plane of
\(2q\) points in each parallel class. We call this the \emph{plane property}. For a set with one point on
each line through \(0\) it suffices for \eqref{eq:sds} (Lemma~\ref{lem:suff}). The planes with \(2q\) points
determine \(P\): they form its dual \(P^*\), and dualizing again recovers \(P\) (Proposition~\ref{prop:dual}).
The dual of a set from the construction is again one (Proposition~\ref{prop:dualrecipe}).
Theorem~\ref{thm:spread} retains the parameters for arbitrary spreads and
abelian height groups, for instance in \(C_2^6\times C_8\) and \(C_3^4\times C_9\).

For odd primes the construction, plane criterion and coordinate dual appear
in the author's earlier preprint \cite[Lemma~5.3, Theorem~5.5]{P2b}. The author's earlier note
\cite{EarlierNote} proves Theorem~\ref{thm:main} and Proposition~\ref{prop:dual} for every prime power, so
these are not new here. This paper adds a proof of Proposition~\ref{prop:dualrecipe}, the groups of
Theorem~\ref{thm:spread} and the comparisons of Section~\ref{sec:comp}. The examples at \(q=3\) and some at
\(q=4\) are equivalent to those of Gordon \cite[Proposition~2.3]{Gordon2023}
and He and Wu \cite[Theorem~5.3]{HeWu2026}, respectively.
The spread argument builds on Dillon \cite[Theorem~5.1]{Dillon1985}
and Davis \cite[Corollary~6.2]{Davis1992}.
Section~\ref{sec:credit} distinguishes earlier results from the steps given here.

\subsection*{Limits}
For prime powers that are not primes we do not claim the converse, that every set with one point on
each line through \(0\) that gives a signed difference set has the plane property. The family does not
contain all signed difference sets with these parameters. At \(q=3\) a set stored in Gordon's table for
\(C_3^3\) is not a transversal (Appendix~\ref{sec:table}), and at \(q=7\) Proposition~\ref{prop:classes}
shows a transversal with the plane property that is outside the family. There is no formal (Lean) proof of the results.

\section{Definitions and the recipe}\label{sec:recipe}

Let \(F=\F_q\) and \(V=F^3\). A \emph{transversal} is a set \(P\) of \(q^2+q+1\) nonzero vectors of
\(V\) with exactly one on each line of \(V\) through \(0\). A \emph{plane off \(0\)} is an affine plane
\(\{x:f(x)=c\}\) with \(f\) a nonzero linear form and \(c\ne0\). Its \emph{parallel class} is here the
set of the \(q-1\) planes \(f=c\) with \(c\ne0\).

Write \(V=U\oplus M\) with \(U=F^2\times\{0\}\) and \(M=Fe\), \(e=(0,0,1)\). Choose
\begin{itemize}
\item a line \(d_0\) of \(U\) through \(0\), a nonzero \(\ell\in d_0\), and \(a\in U\) not on \(d_0\);
\item a height \(z(d)\in F^*\) for each of the other \(q\) lines \(d\) of \(U\) through \(0\), such that
every element of \(F^*\) is used once, except one value \(z_*\), which is used twice.
\end{itemize}
Put \(L=\ell+M\), \(H_0=a+d_0\) and \(H_d=z(d)e+d\) for \(d\ne d_0\), and
\begin{equation}\label{eq:D}
  D=[L]-[M]+[H_0]+\sum_{d\ne d_0}[H_d].
\end{equation}
We call \((d_0,\ell,a,z)\) the \emph{data} of the recipe. The image of \(D\) under an invertible linear
map of \(V\) is called a \emph{recipe set} as well; such maps preserve \eqref{eq:sds}, transversals and
plane sections.

In coordinates, take \(\ell=(1,0,0)\), \(a=(0,1,0)\), \(d_0=F(1,0,0)\), and
\(z(F(d,1,0))=t_d\) for \(d\in F\). Then the positive part of \(D\) is
the set of Theorem~\ref{thm:intro} with \(t(d)=t_d\), namely
\begin{equation}\label{eq:Tt}
 T_t=\{(0,0,z_*)\}\cup\{(1,0,s)\}\cup\{(s,1,0)\}\cup\{(sd,s,t_d):s\ne0\},
\end{equation}
where \(s\) and \(d\) run over \(F\). Every recipe set is linearly equivalent to some \(T_t-[0]\): use the
basis \(\ell,a,e\).

\begin{example}\label{ex:three}
Let \(q=3\), \(\ell=(1,0,0)\), \(a=(0,1,0)\) and \(t=(t_0,t_1,t_2)=(1,1,2)\), so \(z_*=1\). Writing
\(xyz\) for \((x,y,z)\), the lines are \(L=\{100,101,102\}\), \(M=\{000,001,002\}\),
\(H_0=\{010,110,210\}\), \(\{001,011,021\}\), \(\{001,111,221\}\) and \(\{002,122,212\}\). The point \(001\)
has coefficient \(2-1=1\), the point \(002\) has \(1-1=0\), and \(0\) has \(-1\). So
\[
P=\{001,010,011,021,100,101,102,110,111,122,210,212,221\},
\]
with \(13\) points, and \(D=[P]-[0]\) is an \(\SDS(27,14,5)\) in \(C_3^3\).
\end{example}

\section{The main theorem}\label{sec:main}

\begin{theorem}\label{thm:main}
For every prime power \(q\) and every choice of data, \(D=[P]-[0]\) with \(P\) a transversal, every
plane off \(0\) meets \(P\) in \(q\) or \(2q\) points, with exactly one plane of \(2q\) points in each
parallel class, and
\[
 DD\inv=q^2[0]+(q+2)[V].
\]
So \(D\) is an \(\SDS(q^3,q^2+q+2,q+2)\) in \((\F_q^3,+)\), which is \(C_p^{3m}\) for \(q=p^m\).
\end{theorem}

For \(q=2\) the recipe has no free height (\(z(d)=1\) on both lines), \(P=V\setminus\{0\}\), and
\(D=[V]-2[0]\) is the \(\SDS(8,8,4)\) with one negative element and full support. This is the type
\((v,v,v-4)\) that Gordon sets aside as trivial, in the paragraph before Proposition~2.1 of
\cite{Gordon2023}.

\begin{lemma}[Line and plane]\label{lem:line}
Let \(b+Fw\) be a line and \(f=c\) a plane. If \(f(w)\ne0\), the line meets the plane in exactly one
point. If \(f(w)=0\), it lies in the plane when \(f(b)=c\) and misses it otherwise.
\end{lemma}
\begin{proof}
\(f(b+sw)=f(b)+sf(w)\).
\end{proof}

\begin{lemma}[Coefficients]\label{lem:coef}
\(D=[P]-[0]\) with \(0\notin P\) and \(|P|=q^2+q+1\).
\end{lemma}
\begin{proof}
Lines \(H\) at different heights are disjoint, and \(H_0\) is the only one at height \(0\). Two lines
\(H_d\) at the same height \(z\) meet only in \(ze\). Hence the only overlap among the lines \(H\) is
the point \(z_*e\). The line \(L\) meets height \(z\) only in \(\ell+ze\). That point is on \(H_d\) only if
\(\ell\in d\), which fails for \(d\ne d_0\), and it is on \(H_0\) only if \(\ell\in a+d_0\), which fails since
\(\ell\in d_0\) and \(a\notin d_0\). So \(L\) is disjoint from every line \(H\), and from \(M\) because
\(\ell\ne0\). The axis \(M\) misses \(H_0\) and meets \(H_d\) exactly in \(z(d)e\). So on \(M\) the
coefficient of \(D\) is \(-1\) at \(0\), \(-1+2=1\) at \(z_*e\), and \(-1+1=0\) at the other points; off
\(M\) it is \(0\) or \(1\). The sum of the coefficients is \(q-q+q+q\cdot q=q^2+q\), so
\(|P|=q^2+q+1\).
\end{proof}

For a nonzero linear form \(f\) and \(c\in F\) let \(S_f(c)\) be the sum of the coefficients of \(D\) on
the plane \(f=c\). We compute it by adding the signed numbers of points of the \(q+3\) lines in
\eqref{eq:D}; a point on two lines is counted twice, as in \eqref{eq:D}. For a
condition \(E\) let \(\ind{E}\) be \(1\) if \(E\) holds and \(0\) otherwise.

\begin{lemma}[Plane sums]\label{lem:planes}
Write \(f(u+ze)=g(u)+\gamma z\) with \(g\) a linear form on \(U\) and \(\gamma\in F\). Then
\(S_f(0)=q\), and \(S_f(c)=q+q\,\ind{c=c_0(f)}\) for \(c\ne0\), where \(c_0(f)\ne0\) is given by
Table~\ref{tab:cases}.
\end{lemma}

\begin{table}[ht]
\caption{The five cases of a nonzero form \(f=(g,\gamma)\).}\label{tab:cases}
\begin{tabular}{llllc}
\toprule
case & \(g\) & \(\gamma\) & \(\ker g\) & \(c_0(f)\)\\
\midrule
A & \(=0\) & \(\ne0\) & \(U\) & \(\gamma z_*\)\\
B1 & \(\ne0\) & \(\ne0\) & \(d_0\) & \(g(a)\)\\
B2 & \(\ne0\) & \(\ne0\) & \(d_1\ne d_0\) & \(\gamma z(d_1)\)\\
C1 & \(\ne0\) & \(=0\) & \(d_0\) & \(g(a)\)\\
C2 & \(\ne0\) & \(=0\) & \(d_1\ne d_0\) & \(g(\ell)\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Let \(c\ne0\) and use Lemma~\ref{lem:line} for each line.

\emph{Case A.} The plane is \(z=h\) with \(h=c/\gamma\ne0\). \(L\) and \(M\) meet it once each and cancel.
\(H_0\) misses it. \(H_d\) lies in it if \(z(d)=h\) and misses it otherwise; two lines have height
\(z_*\) and one line has each other nonzero height. So \(S_f(c)=q(1+\ind{h=z_*})\).

\emph{Case B1.} \(L\) and \(M\) cancel. The direction of \(H_0\) is in \(\ker f\) and \(f(a)=g(a)\ne0\), so
\(H_0\) contributes \(q\,\ind{c=g(a)}\). Each of the \(q\) lines \(H_d\) has a direction outside \(\ker g\) and
contributes \(1\).

\emph{Case B2.} \(L\) and \(M\) cancel. \(H_0\) contributes \(1\), and so does each of the \(q-1\) lines
\(H_d\) with \(d\ne d_1\). The line \(H_{d_1}\) has its direction in \(\ker f\) and
\(f(z(d_1)e)=\gamma z(d_1)\), so it contributes \(q\,\ind{c=\gamma z(d_1)}\).

\emph{Case C1.} On \(L\) the form is \(g(\ell)=0\), and on \(M\) it is \(0\), so both miss the plane. \(H_0\)
contributes \(q\,\ind{c=g(a)}\), and each of the \(q\) lines \(H_d\) contributes \(1\).

\emph{Case C2.} On \(L\) the form is \(g(\ell)\), which is not \(0\) since \(\ell\notin d_1\), so \(L\)
contributes \(q\,\ind{c=g(\ell)}\). \(M\) misses the plane. \(H_0\) contributes \(1\), and so does each
of the \(q-1\) lines \(H_d\) with \(d\ne d_1\). On \(H_{d_1}\) the form is \(0\), so it misses the plane.

In each case \(S_f(c)=q+q\,\ind{c=c_0(f)}\) with \(c_0(f)\ne0\). The sum of \(S_f(c)\) over all \(c\) is
\(q^2+q\), and the terms with \(c\ne0\) add up to \(q(q-1)+q=q^2\), so \(S_f(0)=q\).
\end{proof}

\begin{lemma}\label{lem:transversal}
\(P\) is a transversal.
\end{lemma}
\begin{proof}
There are \(q^2+q+1=|P|\) lines through \(0\), so it is enough that none of them holds two points of
\(P\). At height \(0\), \(P\) consists of \(H_0\) and \(\ell\). The line \(H_0\) misses \(0\), so it meets each
line of \(U\) through \(0\) at most once, and it misses \(d_0\), which holds \(\ell\). For the points at
height \(z\ne0\) use the map \(u+ze\mapsto u/z\) into \(U\): two points on one line through \(0\) have the
same image. The images are \(\ell/t\) for the points \(\ell+te\) with \(t\ne0\), which run once over
\(d_0\setminus\{0\}\); the images of the points of \(H_d\) other than \(z(d)e\), which run once over
\(d\setminus\{0\}\); and \(0\) for \(z_*e\). The sets \(d\setminus\{0\}\) over the \(q+1\) lines \(d\) of
\(U\), together with \(\{0\}\), partition \(U\). So the map is injective on these points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:coef} and~\ref{lem:transversal}, \(D=[P]-[0]\) with \(P\) a transversal. A plane
\(f=c\) off \(0\) meets \(P\) in \(S_f(c)\) points, so Lemma~\ref{lem:planes} gives the plane counts.
Lemma~\ref{lem:suff} below, whose proof does not use this theorem, gives the group ring equation.
\end{proof}

\section{The plane criterion}\label{sec:criterion}

\begin{lemma}[Sufficiency]\label{lem:suff}
Let \(q\) be a prime power and \(P\) a transversal of \(\F_q^3\).
\begin{enumerate}
\item[(i)] If every plane off \(0\) meets \(P\) in \(q\) or \(2q\) points, exactly one of them in
each parallel class in \(2q\) points, then \([P]-[0]\) is an \(\SDS(q^3,q^2+q+2,q+2)\).
\item[(ii)] If every plane off \(0\) meets \(P\) in a multiple of \(q\) points, then the hypothesis of
\textup{(i)} holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Put \(D=[P]-[0]\) and let \(c_0(f)\) be the value with \(2q\) points of \(P\) on \(f=c_0(f)\). The plane
\(f=0\) holds the points of \(P\) on its \(q+1\) lines through \(0\), and \(0\) itself, so the sum of \(D\) on
it is \((q+1)-1=q\). Fix a nontrivial additive character \(\psi\) of \(\F_q\). Every character of
\((V,+)\) is \(\chi_f(x)=\psi(f(x))\) for exactly one linear form \(f\). For \(f\ne0\), since
\(\sum_{c\ne0}\psi(c)=-1\),
\begin{equation}\label{eq:chi}
 \chi_f(D)=q+q\sum_{c\ne0}\psi(c)+q\,\psi(c_0(f))=q\,\psi(c_0(f)),
\end{equation}
so \(|\chi_f(D)|^2=q^2\). Also \(\chi_0(D)=q^2+q\), and \((q^2+q)^2=q^2+(q+2)q^3\). The element
\(q^2[0]+(q+2)[V]\) has the same character values as \(DD\inv\), so the two are equal. Here
\(k=q^2+q+2\) and \(k-\lambda=q^2\).

(ii) Let \(a_i\) be the number of planes off \(0\) with \(iq\) points of \(P\), and \(\theta=q^2+q+1\). There are
\(q^3-1\) planes off \(0\). Each point of \(P\) lies on \(q^2\) of them, and two points of \(P\), being
linearly independent, lie together on \(q\) of them. Counting planes, incidences and ordered pairs gives
\[
 \sum_i a_i=(q-1)\theta,\qquad \sum_i i\,a_i=q\theta,\qquad \sum_i iq(iq-1)\,a_i=q\theta(q^2+q).
\]
Hence \(\sum_i i^2a_i=(q+2)\theta\) and
\(\sum_i(i-1)(i-2)a_i=\theta\bigl((q+2)-3q+2(q-1)\bigr)=0\). All terms are nonnegative, so every plane off
\(0\) has \(q\) or \(2q\) points. In one parallel class the \(q-1\) planes hold
\(\theta-(q+1)=q^2\) points, so exactly one of them has \(2q\).
\end{proof}

By (ii), the condition on parallel classes in (i) follows from the condition on the plane counts.

\begin{proposition}[{\cite[Lemma~5.3]{P2b}; cited}]\label{prop:crit}
Let \(q\) be an odd prime and \(P\) a transversal. The following are equivalent:
\([P]-[0]\) is an \(\SDS(q^3,q^2+q+2,q+2)\); every plane off \(0\) meets \(P\) in \(q\) or \(2q\) points;
every plane off \(0\) meets \(P\) in a multiple of \(q\) points.
\end{proposition}

The earlier preprint proves this with a fourth equivalent condition on power sums; it is not proved again
here. The argument of Lemma~\ref{lem:suff} is the one given there for odd primes, written for every prime power.

\begin{remark}[Neighbouring statements]\label{rem:neighbours}
The first three credits repeat \cite[Remark~5.4]{P2b}. A weighted point set that
every affine plane meets in a multiple of \(p\) points is called \(p\)-divisible by Kiss, Mark\'o, Nagy
and Somlai \cite{KissMarkoNagySomlai2026}; their Proposition~3.1 identifies the span of the
indicator functions of the affine planes of \(\F_p^3\). The step from ``multiple of \(q\)'' to
``\(q\) or \(2q\)'' is the equality case of an inequality quoted as Lemma~3.4 by Chen and Feng
\cite{ChenFeng2012} and attributed there to Ma. Pagani and Pianta \cite{PaganiPianta2021}
define the power sum polynomial of a point set, which is the language of the fourth condition mentioned above.
Two preprints of November 2026, by Deng, Li and Zhang \cite[Theorem~1.1]{DengLiZhang2026} and by Sziklai
\cite[Theorem~1.1]{Sziklai2026}, state that for a prime \(p\) a set of \(p^2\) points of \(\F_p^3\) that
every affine plane meets in a multiple of \(p\) points is a union of \(p\) parallel lines. Here \(P\) has
\(p^2+p+1\) points and the planes through \(0\) meet it in \(p+1\), so their hypothesis does not hold.
\end{remark}

\section{The dual}\label{sec:dual}

Let \(P\) be a transversal that satisfies the hypothesis of Lemma~\ref{lem:suff}(i). For each line of the
dual space \(V^*\) through \(0\), let \(u\) be the form on it for which \(\{x:u(x)=1\}\) is the plane of its
parallel class with \(2q\) points of \(P\). Let \(P^*\) be the set of these \(q^2+q+1\) forms. We
identify \(V^{**}\) with \(V\) in the usual way.

\begin{proposition}[Dual involution]\label{prop:dual}
\(P^*\) is a transversal of \(V^*\) that satisfies the hypothesis of Lemma~\ref{lem:suff}\textup{(i)}. So
\([P^*]-[0]\) is an \(\SDS(q^3,q^2+q+2,q+2)\) in \((V^*,+)\cong(V,+)\). Moreover \(P^{**}=P\).
\end{proposition}
\begin{proof}
The plane \(su=c\) is the plane \(u=c/s\), so \(c_0(su)=s\,c_0(u)\); each line of \(V^*\) through \(0\) has
exactly one form with \(c_0=1\), and \(P^*\) is a transversal. By \eqref{eq:chi} and Fourier inversion,
with \(f=su\), \(u\in P^*\), \(s\ne0\), for every \(x\in V\)
\begin{align*}
 q^3D(x)&=q^2+q+q\sum_{u\in P^*}\sum_{s\ne0}\psi\bigl(s(1-u(x))\bigr)\\
 &=q^2+q+q\sum_{u\in P^*}\bigl(q\,\ind{u(x)=1}-1\bigr)=q^2\nu_x-q^3,
\end{align*}
where \(\nu_x\) is the number of \(u\in P^*\) with \(u(x)=1\). So
\begin{equation}\label{eq:Nx}
 \nu_x=q+q\,D(x),
\end{equation}
which is \(2q\) for \(x\in P\) and \(q\) for the other \(x\ne0\). A plane of \(V^*\) off \(0\) is
\(\{u:u(y)=c\}\) with \(y\ne0\) and \(c\ne0\), that is \(\{u:u(y/c)=1\}\). It meets \(P^*\) in \(\nu_{y/c}\)
points, which is \(2q\) exactly when \(y/c\) is the point of \(P\) on the line \(Fy\). This happens once in
each parallel class, and it says that the point of \(P^{**}\) on \(Fy\) is the point of \(P\) on \(Fy\).
\end{proof}

\begin{proposition}[Dual of the recipe]\label{prop:dualrecipe}
Let \(P\) be the transversal of the recipe with data \((d_0,\ell,a,z)\). Write a form as \((g,\gamma)\) with
\(f(u+ze)=g(u)+\gamma z\), and let \(U^*=\{(g,0)\}\) and \(e^*=(0,1)\). Then \([P^*]-[0]\) is the recipe set
in \(V^*=U^*\oplus Fe^*\) with data
\[
 d_0^*=\{g:g(d_0)=0\},\quad \ell^*\in d_0^*\text{ with }\ell^*(a)=1,\quad
 a^*\text{ any }g\text{ with }g(\ell)=1,
\]
and height \(1/z(d)\) on the line \(d^\perp=\{g:g(d)=0\}\) for each \(d\ne d_0\). The value used twice is
\(1/z_*\).
\end{proposition}
\begin{proof}
By Table~\ref{tab:cases}, \(c_0(f)=1\) exactly in these cases:
\begin{itemize}
\item \(g=0\) and \(\gamma=1/z_*\): one point of the axis \(Fe^*\);
\item \(g\ne0\), \(g(d_0)=0\), \(g(a)=1\) and \(\gamma\) arbitrary: the vertical line \(\ell^*+Fe^*\);
\item \(\ker g=d_1\ne d_0\) and \(\gamma=1/z(d_1)\): the line \((1/z(d_1))e^*+d_1^\perp\) without its
axis point;
\item \(\ker g\ne d_0\), \(\gamma=0\) and \(g(\ell)=1\): the line \(a^*+d_0^*\) at height \(0\), because
\(\{g:g(\ell)=0\}=d_0^*\), and \(g(\ell)=1\) already excludes \(\ker g=d_0\).
\end{itemize}
The stated data satisfy the conditions of the recipe: \(\ell^*\) is a nonzero element of \(d_0^*\), \(a^*\)
is not on \(d_0^*\), the lines \(d^\perp\) with \(d\ne d_0\) are the \(q\) lines of \(U^*\) other than \(d_0^*\),
and \(d\mapsto1/z(d)\) takes every nonzero value once except \(1/z_*\), which it takes twice. By
the proof of Lemma~\ref{lem:coef} applied to them, the points listed are exactly those of coefficient \(1\).
\end{proof}

\begin{example}\label{ex:dual}
For the set of Example~\ref{ex:three}, writing \(b_1b_2b_3\) for the form
\(b_1x_1+b_2x_2+b_3x_3\),
\[
P^*=\{001,010,011,012,100,101,110,112,120,121,201,211,222\}.
\]
So the 13 planes with \(6\) points of \(P\) are \(b\cdot x=1\) for these \(b\).
\end{example}

\begin{remark}
In coordinates, \cite[Theorem~5.5]{P2b} gives the dual of \(T_t\) for odd primes: it is
the image of \(T_{t'}\) with \(t'(d)=1/t(-d)\) under the exchange of the first two coordinates.
Proposition~\ref{prop:dualrecipe} is the form of that statement without coordinates, for every prime power.
\end{remark}

\section{Other groups: spreads}\label{sec:spread}

The product calculation needs only the additive subgroups underlying the lines of \(U\). Let \(q=p^m\) and \(U=(C_p)^{2m}\). A
\emph{spread} of \(U\) is a set of \(q+1\) subgroups \(S_0,\dots,S_q\) of order \(q\) such that each nonzero
element of \(U\) lies in exactly one of them; the one-dimensional subspaces of \(\F_q^2\) form one.

\begin{theorem}\label{thm:spread}
Let \(S_0,\dots,S_q\) be a spread of \(U=(C_p)^{2m}\), and let \(H\) be an abelian group of order
\(q=p^m\). Choose \(0\ne\ell\in S_0\), \(a\in U\setminus S_0\), \(0\ne z\in H\), and
\(h_1,\dots,h_q\in H\setminus\{0\}\) that take every nonzero value once and \(z\) one extra time. In
\(\Z[U\times H]=\Z[U]\otimes\Z[H]\) put
\[
 B=[a+S_0]\otimes[0]+\sum_{i=1}^q[S_i]\otimes[h_i],\qquad D=B+([\ell]-[0])\otimes[H].
\]
Then \(D\) is an \(\SDS(q^3,q^2+q+2,q+2)\) in \(U\times H\) with one negative element, the
identity.
\end{theorem}
\begin{proof}
\emph{Coefficients.} Over \(u=0\) the coefficients of \(B\) are \(0\) at height \(0\), \(2\) at height
\(z\) and \(1\) at the other heights. Over \(u=\ell\) they are all \(0\), since \(\ell\) lies in \(S_0\) only and
not in \(a+S_0\). Elsewhere they are \(0\) or \(1\). So \(D\) has coefficient \(-1\) at \((0,0)\) and \(0\)
or \(1\) elsewhere. Its coefficient sum is that of \(B\), \(q(q+1)\), so \(q^2+q+1\) coefficients are \(1\).

\emph{The product \(BB\inv\).} For \(i\ne j\) we have \(S_i\cap S_j=0\) and \(|S_i||S_j|=|U|\), so
\([S_i][S_j]\inv=[U]\), also after translation. For \(i=j\) the product is \(q[S_i]\), and
\(\sum_i[S_i]=[U]+q[0]\). With \(h_0=0\) we have \(\sum_i[h_i]=[H]+[z]\), and
\(([H]+[z])([H]+[z])\inv=(q+2)[H]+[0]\). Removing the \(q+1\) diagonal terms,
\begin{align*}
 BB\inv&=q([U]+q[0])\otimes[0]+[U]\otimes\bigl((q+2)[H]-q[0]\bigr)\\
 &=q^2[0]+(q+2)[U\times H].
\end{align*}

\emph{The fibre move.} Put \(t=[\ell]-[0]\) and \(b=[U]+q[0]-[S_0]+[a+S_0]\), the image of \(B\) in
\(\Z[U]\). Translation by \(\ell\) fixes \([U]\), \([S_0]\), \([a+S_0]\) and their inverses, so
\(tb=qt\) and \(tb\inv=qt\); applying the inversion, \(bt\inv=qt\inv\). Since
\([h][H]=[H]\) and \([H][H]\inv=q[H]\), the terms that \(t\otimes[H]\) adds to \(BB\inv\) are
\[
 \bigl(bt\inv+tb\inv+q\,tt\inv\bigr)\otimes[H]=q\bigl(t\inv+t+tt\inv\bigr)\otimes[H]=0,
\]
because \(([0]+t)([0]+t)\inv=[\ell][-\ell]=[0]\). So \(DD\inv=BB\inv\).
\end{proof}

With the lines of \(\F_q^2\) as spread and \(H=(\F_q,+)\) this is the set of Section~\ref{sec:recipe}, so
the proof is a second proof of the group ring equation in Theorem~\ref{thm:main}, without characters.

\subsection*{What follows from earlier constructions}
McFarland \cite[Sections~2--3]{McFarland1973} places translated hyperplanes in
distinct cosets. In dimension two Dillon \cite[Theorem~5.1]{Dillon1985}
already allows \emph{any} spread, with \(q+1\) distinct heights in a group of
order \(q+2\). This gives an ordinary difference set. For the distinct-height
construction see also \cite[Section~2.1, Theorem~6]{Kolsch}. The spread sum
above is \cite[Example~3.2, (20)]{JedwabLi2022}.

In our group \(G=U\times H\), delete one block \(S_j\times\{z\}\) at the
repeated height from \(B\). The remaining set \(R\) has one block at each
height. For field lines this is Davis's construction
\cite[Theorem~6.1, Corollary~6.2]{Davis1992}, as described by Davis and
Jedwab \cite[Section~2]{DavisJedwab1997}. Here \(U\) is central of index \(q\)
and \(a\) just changes one coset representative.
For any spread, the diagonal products sum to
\(q([U]+q[0]-[S_j])\otimes[0]\). Each nonzero height difference gives
\(q\) ordered pairs of blocks, each contributing \([U]\).
Thus \(R\) is a semiregular \((q^2,q,q^2,q)\) relative difference set with
forbidden subgroup \(W=S_j\times\{0\}\):
\[
 [R][R]\inv=q^2[0]+q([G]-[W]),\qquad [R][W]=[G].
\]
The second identity holds because every block meets each coset of \(W\)
at its height once. Adding the deleted coset of \(W\) therefore adds
\(2[G]+q[W]\) to the product. This already gives the formula for \(BB\inv\).

The remaining issue is the coefficient \(2\). To see why the move works,
let \(E=[0]\otimes[H]/q\) in the rational group ring and \(X=[(\ell,0)]\).
Since \(E^2=E=E\inv\), the factor \(1-E+XE\) has product \(1\) with its
image under inversion. It translates only the component averaged over
heights. Here \(tb=qt\) gives \((X-1)EB=t\otimes[H]\).
Thus the move preserves the product by elementary projection.
What matters is the choice of fibres that makes the result
integral with exactly one negative point. We found no external source for
this particular choice.

\subsection*{Groups}
For \(m>1\) and \(H\) not elementary abelian the groups are different from those of
Theorem~\ref{thm:main}: examples are \(C_2^4\times C_4\), \(C_2^6\times C_8\) and
\(C_3^4\times C_9\).

For \(C_2^4\times C_4\), Bersenev \cite{Alexbers} already records a set
(Appendix~\ref{sec:table}).

A program checks the theorem from the definition for 14 pairs \((q,H)\) with
\(q\le16\), always with the spread of lines of \(\F_q^2\).

\section{Computations}\label{sec:comp}

The folder \texttt{anc/} has two programs that use only the Python standard library;
\texttt{python3 check\_paper.py -{}-check} runs both and prints which statement each
check belongs to. With field arithmetic built from scratch, for the primes \(3\) to \(41\) and for
\(q=2,4,8,9,16,25,27\) (19 field orders), they take random data of the recipe and check, with exact
integers:
\begin{itemize}
\item \eqref{eq:sds} from all ordered differences, after a random change of basis;
\item that \(P\) is a transversal, the plane counts, and the values \(c_0(f)\) of Table~\ref{tab:cases};
\item that \(P^*\) is the recipe set of Proposition~\ref{prop:dualrecipe}, that \([P^*]-[0]\) satisfies
\eqref{eq:sds}, that \(P^{**}=P\), and \eqref{eq:Nx} for every \(x\ne0\);
\item that the definition rejects each of seven altered recipes, in which one hypothesis is dropped or one
point or sign is changed (five of them at \(q=2\), where the other two do not exist).
\end{itemize}
They also compare the third condition of Proposition~\ref{prop:crit} with the definition on all
\(2^{13}=8192\) transversals at \(q=3\), and on \(30\) and \(9\) transversals at \(q=5\) and \(7\); the two
agree on all of them.

\begin{proposition}[\(q=3\), computed]\label{prop:three}
Exactly \(288\) of the \(8192\) transversals \(P\) of \(\F_3^3\) give a signed difference set
\([P]-[0]\) with parameters \((27,14,5)\). They form one orbit of \(\GL(3,3)\). The orbit contains
all recipe sets and the set of nonzero squares of \(\F_{27}\).
\end{proposition}
\begin{proof}
By computation: the orbit of the set of Example~\ref{ex:three} under all \(11{,}232\)
elements of \(\GL(3,3)\) has \(288\) members, the same as the list found from the definition.
\end{proof}

The nonzero squares of \(\F_{27}\) with \(N=\{0\}\) are the set of Gordon
\cite[Proposition~2.3]{Gordon2023} for \(v=27\). So at \(q=3\) the family is Gordon's example up to a linear
map, as \cite{P2b} also reports.

\begin{proposition}[\(q=4\), computed]\label{prop:four}
Of the \(36\) maps \(t\) at \(q=4\), exactly \(12\) give a set \(T_t-[0]\) that a group automorphism of
\(C_2^6\) takes to the set of He and Wu \cite[Theorem~5.3 with \(m=3\)]{HeWu2026}.
\end{proposition}
\begin{proof}
He and Wu's positive part is the union of three members of a spread of \(\F_2^6\) by subgroups of order
\(8\), without \(0\). Three subgroups \(A_1,A_2,A_3\) of order \(8\) that meet pairwise in \(0\) are all
equivalent under \(\GL(6,2)\): \(\F_2^6=A_1\oplus A_2\), and \(A_3\) is the graph of an isomorphism
\(A_1\to A_2\), which can be taken to be any fixed one. So \(T_t-[0]\) is
equivalent to their set if and only if \(T_t\) is the union of three such subgroups without \(0\).
A program lists the subgroups of order \(8\) in \(T_t\cup\{0\}\) for each \(t\); the condition holds
for \(12\) maps.
\end{proof}

The earlier preprint \cite{P2b} reports the equivalence for some maps \(t\). The other \(24\) maps
give sets that no automorphism takes to He and Wu's.

\begin{proposition}[\(q=5\) and \(q=7\), computed]\label{prop:classes}
\textup{(a)} The \(240\) maps \(t\) at \(q=5\) give at least six classes of sets \(T_t\) under
\(\GL(3,5)\).
\textup{(b)} The set of the dataset \cite{Dataset} for \(\SDS(125,32,7)\) on \(C_5^3\) is a recipe set.
\textup{(c)} The set of the dataset for \(\SDS(343,58,9)\) on \(C_7^3\) is a transversal with the plane
property of Lemma~\ref{lem:suff}\textup{(i)}, and it is not a recipe set.
\end{proposition}
\begin{proof}
(a) Count the affine lines with \(5\) and with \(4\) points in \(T_t\). The pairs of counts are
\((4,13)\), \((4,16)\), \((4,17)\), \((5,14)\), \((5,15)\) and \((7,9)\), and they are
invariant under \(\GL(3,5)\).

(b) In the basis \(\ell=(2,1,3)\), \(a=(0,2,1)\), \(e=(1,0,4)\) the positive part is \(T_t\) with
\((t_0,\dots,t_4)=(1,4,3,4,2)\).

(c) A recipe set has at least four full lines in \(P\), namely \(L\), \(H_0\) and the two lines \(H_d\) at
height \(z_*\). The stored set contains no full line. Its plane property is
checked by the same program.
\end{proof}

The earlier preprint \cite[Section~5.4]{P2b} reports, by computation, that the maps at \(q=5\) give seven
classes under \(\GL(3,5)\), and that every transversal of \(\F_5^3\) with the plane property is in the family.
The earlier note \cite{EarlierNote} reports parts (b) and (c).

So the family is not one equivalence class, and it does not contain every transversal with the plane
property.

\section{Earlier work and credit}\label{sec:credit}

Table~\ref{tab:prior} gives the relation of each statement to earlier work. No claim of priority is made.

\begin{table}[ht]
\caption{Relation to earlier work.}\label{tab:prior}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
statement & label & source\\
\midrule
Theorem~\ref{thm:main}, odd primes & proved in & \cite[Theorem~5.5]{P2b}\\
Theorem~\ref{thm:main}, \(q=2\) & special case known & Gordon \cite[Section~2]{Gordon2023}\\
Theorem~\ref{thm:main}, \(q=3\) & special case known & Gordon \cite[Proposition~2.3]{Gordon2023}\\
Theorem~\ref{thm:main}, parameters at \(q=4\) & special case known & He and Wu \cite[Theorem~5.3]{HeWu2026}\\
Theorem~\ref{thm:main}, every prime power & proved in & \cite{EarlierNote}. The plane count is already in \cite{P2b}, with direct SDS checks at \(4,8,9\)\\
Lemma~\ref{lem:suff}, odd primes & proved in & \cite[Lemma~5.3]{P2b}; see Remark~\ref{rem:neighbours}\\
Lemma~\ref{lem:suff}(i), other prime powers & proved in & \cite{EarlierNote}\\
Lemma~\ref{lem:suff}(ii), other prime powers & follows from & the counting argument of \cite[Lemma~5.3]{P2b}\\
Proposition~\ref{prop:dual} & proved in & \cite{EarlierNote}. See also the coordinate dual in \cite{P2b}\\
Proposition~\ref{prop:dualrecipe}, odd primes & proved in & \cite[Theorem~5.5]{P2b}, in coordinates\\
Proposition~\ref{prop:dualrecipe}, other prime powers & stated in & \cite{EarlierNote} without proof. The proof here uses Table~\ref{tab:cases}\\
Propositions~\ref{prop:three} and~\ref{prop:classes}(a) & reported in & \cite[Section~5.4]{P2b}, with seven classes at \(q=5\)\\
Proposition~\ref{prop:classes}(b), (c) & reported in & \cite{EarlierNote}\\
Theorem~\ref{thm:spread}, \(C_2^4\times C_4\) & special case known & sets by Bersenev \cite{Alexbers} and later sources (Table~\ref{tab:rows})\\
Theorem~\ref{thm:spread}, the multiset \(B\) & follows from & Davis \cite{Davis1992} for field lines, as in \cite{DavisJedwab1997}, and the spread argument of \cite{Dillon1985}\\
Theorem~\ref{thm:spread}, signed choice of fibres & not found in external sources checked & Classical block product and a projection. See Section~\ref{sec:spread} for the signed choice of fibres\\
\bottomrule
\end{tabular}
\end{table}

\emph{Other sources on signed difference sets.} He, Chen and Ge \cite{HeChenGe2024} give
several constructions; we did not locate this general family in their preprint. A recent paper of Gordon \cite{Gordon2026} treats mainly cyclic groups; no family
with these parameters was found in it. On the row \(C_2^4\times C_4\) the sources compared in \cite{Dataset} also include snapss-dev \cite{Snapss},
the ProofXiv paper of bay \cite{ProofXivSmall}, Schneider \cite{Solverz}, Dinkale \cite{Dinkale} and
Stapleton \cite{Stapleton1}.

\emph{A related family.} Subtracting \([W]\) from \([R]\) gives the
parameters \((q^3,q^2+q-2,q-2)\). Indeed \(R\) meets \(W\) once, and
the product changes by \(-2[G]+q[W]\). Translation by the negative of
the intersection point normalizes it to \(0\) while fixing \(W\).
In order of the recorded dates, all in 2026, see He and Wu \cite[Theorem~5.6]{HeWu2026} (24 August) for
\(q=5\) in \(C_5^3\), Machina Mathematica \cite{Machina} (snapshot of 30 August) for graphs of perfect
nonlinear maps, Gokanakonda \cite[Theorem~2.2]{Gokanakonda} (13 September) for the same parameters via a
hyperoval when \(q=2^m\), and Schneider \cite{Solverz} (I15 and C30, November) and
\cite[Lemma~6.2]{P2b} (4 December) for the subtraction.

\emph{Finite geometry.} Ball and Lavrauw \cite[Theorems~2.2 and~2.4]{BallLavrauw2006} treat sets of
\(q^2\) points and the directions they do not determine. Napolitano \cite[Theorem~1.1]{Napolitano2022}
treats sets of \(q^2+q+1\) points of \(\mathrm{PG}(3,q)\) and assumes three plane sizes and a condition on
external lines.
Counting the plane at infinity, \(P\) has section sizes \(0,q,q+1,2q\)
for \(q>2\), and \(0,3,4\) for \(q=2\). The \(q+1\) sections also exclude
type \((0,mq,2mq)_2\) as studied by Innamorati, Zannetti and Zuanni
\cite{InnamoratiZannettiZuanni2020}.

\emph{Search limits.} Searches of arXiv, OpenAlex and the web on 24, 26
and 27 December 2026 covered titles, abstracts and selected passages.
These include the construction sections of McFarland, Dillon and Davis,
and the opening and closing sections of Davis and Jedwab, leaving their
recursive constructions largely unread. For Dillon's thesis \cite{Dillon1974},
Arasu and Dillon \cite{ArasuDillon1999}, Pott \cite{Pott1995} and
\cite{InnamoratiZannettiZuanni2020} we had only records, abstracts or
opening passages. McFarland, Dillon and Davis were read as text indexed by the publishers. In the last
review the theorem numbers of McFarland, Dillon \cite{Dillon1985}, Davis, Ball and Lavrauw, and Napolitano
could not be compared with the originals again. A lead on sets of type \((m,n)\) by Tallini Scafati
(1981) remains unidentified.

\section{Provenance and AI use}\label{sec:ai}

Human understanding: none. No person has read the proofs, the programs or the data of this paper. A.~J.~Johnson
directed the AI sessions and chose what to deposit, and has not checked the mathematics. All readings and
checks named below were made by AI systems.

\emph{Results.} Claude (Anthropic) sessions wrote the earlier preprint \cite{P2b}, which has the construction for
odd primes, the plane criterion and the dual in coordinates. A GPT (OpenAI) Codex session produced the statement
for every prime power, a character-sum proof and the statement that the dual of a recipe is a recipe. A second
GPT session produced the group ring proof for spreads. A Claude session wrote the plane-section proof of
Section~\ref{sec:main}, and a Claude session (Claude Fable~5.2) wrote the proof of
Proposition~\ref{prop:dualrecipe}.

\emph{Text and programs.} Claude sessions wrote the earlier versions \cite{EarlierNote}, the two programs, the literature
searches and the text through version 1.2 (among them Claude Opus~5.6).

\emph{Checks.} Claude sessions derived the proofs again on 11, 23 and 24 December 2026, the last two with Claude
Fable~5.2 and separately written programs. GPT sessions audited the citations (14 December) and refereed the
paper with programs of their own (24 December, OpenAI Codex, requested configuration GPT 6.3 Astra); that session
also read Ball and Lavrauw \cite{BallLavrauw2006} and Napolitano \cite{Napolitano2022}. On 26 December a Claude
session tested Theorems~\ref{thm:intro} and~\ref{thm:spread} again from their statements alone, and another found the
relation to \cite{DavisJedwab1997}. On 27 December a GPT-6 (OpenAI Codex)
session reviewed all fourteen numbered results and the references, tested
the construction independently, including a non-Desarguesian spread
at \(q=16\), searched the literature again, and revised the text, one check in \texttt{check\_paper.py}, the
data file and the package. On the same day a Claude Opus~5.6 session with three review lanes read that
revision line by line, computed the main statements again from their wording for small \(q\), and compared the
credits with the sources. It found no mathematical error and corrected credits, titles and wording for version 1.4. Other session versions were not recorded.

\emph{Earlier versions.} The short notes \cite{EarlierNote} are dated 7 and
13 December 2026. The revised note gives Theorem~\ref{thm:main},
Lemma~\ref{lem:suff}(i) and Proposition~\ref{prop:dual}, states
Proposition~\ref{prop:dualrecipe} without proof and mentions the spread
variant. Versions 1.0 to 1.3 of this longer paper were not deposited.
Versions 1.3 and 1.4 correct credits and exposition; the numbered statements are those of version 1.2.

\emph{Data.} Table~\ref{tab:rows} is generated from
\texttt{anc/data/table-rows.json}. It records the digests of the version
2.0 table and dataset 1.15 inputs and the Git object for the version 3.0
table. The comparison with the source files is separate from the checks
in \texttt{anc/}.

\emph{Licence.} CC BY 4.0. Gordon's table is also CC BY 4.0.

\appendix
\section{Comparison with Gordon's table}\label{sec:table}

Gordon's table of signed difference sets \cite{GordonTableTwo,GordonTable} has \(70{,}543\) rows. In
version 2.0 its orders are at most \(499\), apart from order \(883\), and it has no row of order \(8\), \(512\) or \(729\). So the
parameters of the family meet the table only at \(q=3,4,5,7\).
Table~\ref{tab:rows} compares three records of the rows at these orders, with the groups that the
theorems of this paper touch or that have the order of a cube of an odd prime. The other groups of order \(64\) are left out.
The columns give Gordon's statuses in versions 2.0 and 3.0 (15 December),
the verdict of dataset 1.15 \cite{Dataset}, and the first and later records
listed in its credits file. All dates are in 2026. They are the dates or
intervals assigned by the dataset, which need not be commit dates.
For Dinkale the dataset uses 2 December, the date on which the repository was created; the cited commit is
dated 24 November. For \(C_7^3\) that is one day before dataset 1.0, so the order in that row rests on the
creation date. Dataset 1.0 \cite{DatasetOne} of 25 November
also records all seven verdicts on rows marked Open in version 2.0,
including the three where another source precedes it.

\begin{table}[ht]
\caption{The rows \((q^3,q^2+q+2,q+2)\) for \(q=3,4,5,7\).
\textup{All} is a status in Gordon's table; for both rows here its comment in version 3.0 credits an
exhaustive search by A.~J. Johnson. A case marked \textup{no row}
was not Open in version 2.0.}\label{tab:rows}

\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{4.1cm}@{}}
\toprule
group & v2.0 & v3.0 & dataset & first public record & also public\\
\midrule
\multicolumn{6}{@{}l}{\(\SDS(27,14,5)\)} \\
\(C_{27}\) & No & No & no row & no row & no row \\
\(C_{3}\times C_{9}\) & Yes & All & no row & no row & no row \\
\(C_{3}^{3}\) & Yes & All & no row & no row & no row \\
\multicolumn{6}{@{}l}{\(\SDS(64,22,6)\)} \\
\(C_{2}^{4}\times C_{4}\) & Open & Yes & set & Bersenev~\cite{Alexbers}, 15~Oct & snapss-dev~\cite{Snapss}, 11~Nov; bay (ProofXiv)~\cite{ProofXivSmall}, 16~Nov; Schneider~\cite{Solverz}, 30~Nov; Dinkale~\cite{Dinkale}, 2~Dec; Stapleton~\cite{Stapleton1}, 2~Dec \\
\(C_{2}^{6}\) & Yes & Yes & no row & no row & no row \\
\multicolumn{6}{@{}l}{\(\SDS(125,32,7)\)} \\
\(C_{125}\) & Open & No & no set & Schneider~\cite{Solverz}, 22~Oct to 19~Nov & Stapleton~\cite{Stapleton2}, 8~Dec \\
\(C_{5}\times C_{25}\) & Open & No & no set & dataset 1.0~\cite{DatasetOne}, 25~Nov & none recorded \\
\(C_{5}^{3}\) & Open & Yes & set & dataset 1.0~\cite{DatasetOne}, 25~Nov & Schneider~\cite{Solverz}, 30~Nov to 4~Dec \\
\multicolumn{6}{@{}l}{\(\SDS(343,58,9)\)} \\
\(C_{343}\) & Open & No & no set & Schneider~\cite{Solverz}, 22~Oct to 19~Nov & Stapleton~\cite{Stapleton2}, 8~Dec \\
\(C_{7}\times C_{49}\) & Open & No & no set & dataset 1.0~\cite{DatasetOne}, 25~Nov & none recorded \\
\(C_{7}^{3}\) & Open & Yes & set & dataset 1.0~\cite{DatasetOne}, 25~Nov & Dinkale~\cite{Dinkale}, 2~Dec; Stapleton~\cite{Stapleton2}, 8~Dec \\
\bottomrule
\end{tabular}
\end{table}

Notes on the rows.
\begin{itemize}
\item \emph{Order 27.} For \(C_3^3\) Gordon \cite[Proposition~2.3]{Gordon2023} already gives a set. Both
noncyclic rows were still Open in the table on 9 August 2026, and Ar\'evalo \cite{Farev} (commit of 9 August) and Masselot
\cite{Masselot} (12 August) record sets in both groups. Version 2.0 stores a set for \(C_3^3\) with
comment ``Noncyclic exhaust''. It has \(N=\{0\}\) and 13 positive points, which lie on only \(10\) of the
\(13\) lines through \(0\), so it is not a transversal. Version 3.0 stores three sets for \(C_3^3\), whose
positive points lie on \(10\), \(9\) and \(13\) lines through \(0\). The third is a transversal, so by
Proposition~\ref{prop:three} it is equivalent to a recipe set.
\item \emph{Order 64.} The table credits the row \(C_2^6\) to He and Wu, Theorem~5.3. The set for
\(C_2^4\times C_4\) is discussed in Section~\ref{sec:spread}.
\item \emph{Orders 125 and 343.} D.~R. Schneider's records are first on the two cyclic
rows among the sources compared. M.~D. Stapleton also records exclusions there. On \(C_5^3\) Schneider, and on \(C_7^3\) A.~Dinkale
and Stapleton, also record sets. Schneider's deposit \cite{Solverz} has a Lean statement for the set on
\(C_5^3\), and Stapleton's repository has one for the set on \(C_7^3\); the dataset also lists Lean
theorems for both. These Lean files were not built for this paper.
\end{itemize}

The two rows \(C_p\times C_{p^2}\) with \(p=5,7\) are also covered by a more general statement, cited here
and not proved: there is no \(\SDS(p^3,p^2+p+2,p+2)\) in \(C_p\times C_{p^2}\) for any prime \(p\ge5\)
\cite[Theorem~2.5 (Theorem Z1)]{Supplement}. Its status is as follows. There is a Lean proof whose statement was
read by AI sessions only, and the written proof depends on lemmas in other files, so
it is not self-contained.

No table row is decided here for the first time.

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}